\documentclass[11pt,reqno]{amsart}

\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\usepackage[letterpaper,margin=1.15in,headheight=14pt]{geometry}
\usepackage{amssymb,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{rgb}{0.08,0.22,0.38}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Ivan Reznikov},
 pdfsubject={Preprint, 14 December 2026},
 pdftitle={Distribution and Fluctuations of One-Omission Representations in an Equation of Erd\H{o}s and Graham}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tuz}{Tengely, Ulas and Zygad\l o}
\DeclareMathOperator{\lcm}{lcm}
\allowdisplaybreaks[1]
\title[Distribution and fluctuations of one-omission representations]
{Distribution and Fluctuations of One-Omission Representations
in an Equation of Erd\H os and Graham}
\author{Ivan Reznikov}
\address{ITMO University, Saint Petersburg, Russia}

\date{14 December 2026}
\subjclass[2020]{Primary 11N37, 11D61}
\keywords{Dyadic representations, relative density, factorial moments,
arithmetic progressions, binary digit sum, central limit theorem}

\begin{document}
\begin{abstract}
Let \(C(k)\) count the representations of \(n/2^n\) as a sum of
\(k\ge2\) terms \(a/2^a\) with distinct positive integer indices
and largest index \(n+k+1\). The positive integer \(n\) varies.
Exactly one index is missing.
On every arithmetic progression of lengths, \(C(k)\) has a limiting
distribution. A finite test determines its support. We compute the
factorial moments and obtain two-term logarithmic asymptotics for
both the point probabilities and the upper tails. We also estimate
the ratios of successive probabilities. The mean over all lengths
is irrational. The error in the summatory function and the binary
digit sum of the endpoint have a joint Gaussian limit on every
arithmetic progression of endpoints. Their covariance is
\((\log_2 Y)/8+O(1)\) for endpoints sampled up to \(Y\).
\end{abstract}
\maketitle

\section{Introduction}

How often can a single length admit many different representations
with just one index missing? For integers \(k\ge2\), let \(C(k)\)
count the tuples of positive integers \((n,a_1,\ldots,a_k)\) with
\begin{equation}\label{eq:eg}
 \frac{n}{2^n}=\sum_{i=1}^{k}\frac{a_i}{2^{a_i}},\qquad
 a_1<\cdots<a_k,\qquad a_k=n+k+1 .
\end{equation}
Each term of the sum is strictly smaller than \(n/2^n\).
Since \(j/2^j\) is nonincreasing for \(j\ge1\), every \(a_i\)
exceeds \(n\). Exactly one integer in \((n,n+k+1]\) is missing.
The starting integer \(n\) varies with the tuple.

Erd\H os \cite{erdos74} and Erd\H os and Graham \cite[p.~63]{eg}
asked about representations without the last constraint in
\eqref{eq:eg}. Borwein and Loring \cite{bl} gave a consecutive block
for every length. For the unrestricted last index, \tuz\
\cite[Conjecture~3.3]{tuz} asked whether the number of representations
is unbounded as the length varies. Davis \cite{scnov} proved this
using one omission. The 12 December extension in the same repository
\cite[Sections~1--2]{scdec} classifies all one-omission representations
and constructs subprogressions on which \(C(k)\ge t\) eventually.
In particular, for each fixed \(t\), the event \(C(k)\ge t\)
has positive lower relative density on every progression.
The repository's review credits the extension to OpenAI Codex.

The question of existence for each prescribed \(n\) has different
quantifiers \cite{erdos88}. Yu's walk criterion \cite{yu5} treats
that question. We use the open 11 December text for comparison.
Two later versions of the same work have restricted files
\cite{restricted}. We make no priority claim relative to those versions.

Here we determine the relative densities themselves and their decay
as \(t\) grows. For a fixed progression \(\mathcal P\) of positive
step, relative density means the limiting proportion among its
members \(2\le k\le X\) as \(X\to\infty\). We write \(\log\)
for the natural logarithm.

\begin{theorem}[Distribution]\label{th:dist}
The mean of \(C\) is the irrational number
\[
  \mu=\frac16+\frac14\sum_{q\ge1}\frac{1}{2^q-1}.
\]
Every nonnegative integer occurs with positive natural density.
On any fixed progression \(\mathcal P\), let
\(\delta_t\) and \(\Delta_t\) denote the relative densities of \(C=t\)
and \(C\ge t\). Both densities exist. For the constants
\(\beta=\beta(\mathcal P)>0,\ \gamma=\gamma(\mathcal P)\)
in \eqref{eq:beta}, each of \(-\log_2\delta_t\) and
\(-\log_2\Delta_t\) equals
\begin{equation}\label{eq:tail}
 \frac{t^2}{2\beta}\left(\log t+\log\log t-\log\beta
                  -\frac32-\frac{\gamma}{\beta}+o(1)\right)
       \qquad(t\longrightarrow\infty).
\end{equation}
On each progression the levels of positive relative density form an
interval of integers unbounded above. Proposition~\ref{prop:levels}
gives its first element by a finite test.
\end{theorem}

For example, on \(k+1\equiv3\bmod14\), the support starts at
one. Yet no individual congruence in \eqref{eq:one} is forced on
that progression. The upper tail and the point probability are
asymptotically equal. Theorem~\ref{th:ratio}
also gives the logarithms of their successive ratios to within \(o(t)\).
To obtain these finer estimates we extend sets of simultaneous
congruences by one index, controlling the loss in density.

A second limit law describes the error in the summatory function.
For integers \(X\ge1\) put
\[
 T(X)=\sum_{k=2}^X C(k),\qquad E(X)=\mu X-T(X).
\]
The error is positive. On each progression the set of limit points
of \(E(X)/\log_2 X\) is \([0,1]\) (Theorem~\ref{th:discrep}).
Typically \(E(X)\) is close to half this logarithm.
Theorem~\ref{th:clt} gives the normal limit, and
Corollary~\ref{cor:joint} gives the joint limit with the number
of ones in the binary expansion of \(X\). Here the progression
selects \(X\). The sum still uses every length \(2\le k\le X\).

The companion manuscript \emph{Simultaneous Omissions and Shortest
Representations in an Equation of Erd\H os and Graham} treats
prescribed numbers of omissions, rigidity and minimality.
For one omission its counting argument gives \eqref{eq:oneid}.
We derive this identity directly below and use no result from that manuscript.

\section{One omission and its mean}\label{sec:one}

Set \(x=k+1\), and for \(q\ge1\) put \(M_q=4(2^q-1)\).
The shift in \(x\) makes the congruence residue equal to its index.

\begin{proposition}[One omission, cf. \cite{scdec}]\label{prop:one}
For \(k\ge2\),
\begin{equation}\label{eq:one}
 C(k)=\ind_{x\equiv4\pmod6}+
       \sum_{1\le q<x}\ind_{x\equiv q\pmod{M_q}}.
\end{equation}
\end{proposition}
\begin{proof}
We give the argument of \cite[Section~1]{scdec} in the indexing
needed for the density calculation. Put \(L=k+1\), \(m=n+L\)
and write the missing index as \(m-r\), with \(1\le r\le k\).
The full block satisfies
\[
 \sum_{j=1}^L (n+j)2^{L-j}=(n+2)2^L-(m+2)
\]
by telescoping. Multiplying \eqref{eq:eg} by \(2^m\) and restoring
the missing term gives \(m+2+(m-r)2^r=2^{L+1}\), or
\begin{equation}\label{eq:oneid}
 (n+L-r)(2^r+1)=2^{L+1}-r-2.
\end{equation}
For fixed \(r\) there is one real solution for \(m\), and it exceeds
\(L\). Indeed, at \(m=L\) the difference \(2^{L+1}-m-2-(m-r)2^r\)
is the positive sum of \(j2^{L-j}\) over the retained offsets.
An integral solution therefore gives a positive \(n=m-L\) and
one tuple, and the tuple determines \(r\).
Thus \(2^{k+2}\equiv r+2\pmod{2^r+1}\) is necessary and sufficient.
Since \(2^r\equiv-1\), the first \(2r\) powers starting at exponent zero
have residues \(2^i,-2^i\), \(0\le i<r\), and the list repeats.
For \(r=1,2,3\) one finds respectively no solution, \(k\equiv0\bmod4\),
and \(k\equiv3\bmod6\). For \(r\ge4\), the residues with a minus sign
have least positive representatives at least \(2^{r-1}+1>r+2\).
Consequently \(r+2=2^{q+1}\) and \(k+2\equiv q+1\bmod 2r\).
Here \(2r=M_q\), and \(q=1\) includes the case \(r=2\).
Since \(q\le r\), necessarily \(q<x\). Conversely \(x\equiv q\bmod M_q\)
and \(q<x\) imply \(x\ge q+2r\), so \(r\le k\). This proves
\eqref{eq:one}, including its strict cutoff. Distinct omissions at
the same \(n\) would remove equal weights at distinct indices
greater than \(n\), which is impossible.
\end{proof}

For example, \(C(127)=0\), whereas \(C(128)=2\). At \(x=129\)
the sum in \eqref{eq:one} has hits at \(q=1\) and \(q=5\), with
moduli \(4\) and \(124\). No \(q\ge6\) can contribute at either
length since a hit requires \(x\ge q+M_q\).

For integers \(X\ge1\), counting the positive multiples of \(M_q\)
in \(x-q\) gives
\begin{equation}\label{eq:sum}
 \sum_{k=2}^{X} C(k)=
 \left\lfloor\frac{X+3}{6}\right\rfloor+
 \sum_{q=1}^{X}\left\lfloor\frac{X+1-q}{M_q}\right\rfloor
 =\mu X+O(\log X).
\end{equation}
The left side is zero at \(X=1\). Take the ordinary floor
contribution to be zero for \(q>X\).
For \(X\ge2\), with \(J=\lfloor\log_2 X\rfloor\), we have
\begin{equation}\label{eq:error}
 \mu X-J-1\le\sum_{k=2}^X C(k)\le\mu X+\frac12.
\end{equation}
For \(q=j+1\le J\), subtracting the corresponding floor from
\(X/M_q\) gives a loss between zero and
\(1+(j-1)/M_q\le1+(j-1)/(4\cdot2^j)\), using integrality of
the residue and \(M_1=4\). These corrections telescope to
\(\sum_{0\le j<J}(j-1)/(4\cdot2^j)=-J/2^{J+1}\).
For \(j\ge J\) the floors vanish and \(M_{j+1}\ge6\cdot2^j\),
so the omitted tail contributes at most \(2/3\).
The exceptional floor differs from \(X/6\) by a quantity between
\(-1/3\) and \(1/2\), giving \eqref{eq:error}. The irrationality of
\(\mu\) follows from Erd\H os's theorem on the Lambert series at \(1/2\) \cite{lambert}.
The certificate uses Morris's formalization of an argument via
Borwein's approximants \cite{borwein92,morris}.

\subsection{Higher moments and existence of densities}
We call the indices \(q\ge1\) in \eqref{eq:one} ordinary.
Use \(*\) for the exceptional class \(x\equiv4\bmod6\)
and put \(M_*=6\). Call a tuple of indices \emph{compatible} if their
congruences have a common solution, ignoring the cutoff \(q<x\).
For \(d\ge1\), let \((y)_d=y(y-1)\cdots(y-d+1)\). Then
\begin{equation}\label{eq:moment}
 \sum_{k=2}^{X}(C(k))_d
  = X\!\!\sum_{\substack{(i_1,\ldots,i_d)\ \mathrm{compatible}\\
                          i_j\ \mathrm{distinct}}}
       \frac1{\lcm(M_{i_1},\ldots,M_{i_d})}
       + O_d((\log X)^d).
\end{equation}
The tuples are ordered. For each compatible tuple with ordinary
indices at most \(J=\lfloor\log_2(X+1)\rfloor\) the simultaneous
count is \(X/\lcm+O_d(1)\). The cutoff can remove only the first
representative \(x=q\) of each ordinary class. With largest ordinary
index \(q>J\) there are \(O_d(q^{d-1})\) tuples, each contributing
at most \(1/M_q\) to the series. This proves absolute convergence
and the stated error.

On \(\mathcal P=\{k\ge2:k+1\equiv b\bmod D\}\)
with \(D\ge1\), add this congruence to each compatibility test
and include \(D\) in the least common multiple. The same proof
gives \eqref{eq:moment} for the restricted sum with these changes.
The error constant is independent of \(b,D\), since a nonempty
intersection still gives a single residue class. Dividing by the
number of sampled lengths, each term of the limiting relative moment
is \(D/\lcm(D,M_{i_1},\ldots,M_{i_d})\).

Retain the exceptional class and only the ordinary indices \(q\le J\)
in \eqref{eq:one}. The truncated count is eventually periodic.
For each \(J\ge1\) the upper relative density of the set where the
truncation changes the count is at most
\begin{equation}\label{eq:trunc}
 D\sum_{q>J}M_q^{-1}\ll_D 2^{-J}.
\end{equation}
This follows by counting the positive multiples as in \eqref{eq:sum},
before taking the limit in \(X\). Thus every event \(C(k)\in S\), for any subset \(S\) of the
nonnegative integers, has a relative density. Indeed its lower and
upper densities are both within the bound \eqref{eq:trunc} of the
same periodic approximation. The level densities sum to one since
the truncated count is at most \(J+1\). This periodic approximation
is an instance of the rational sets studied in \cite{bklr}.

In particular, put \(\Lambda_J=\lcm(D,M_1,\ldots,M_J)\) for \(J\ge1\).
For \(J\ge2\) we have \(6\mid\Lambda_J\). Let \(h_J(u)\) count the
congruences in \eqref{eq:one} satisfied by \(u\) among \(*,1,\ldots,J\),
ignoring the cutoff. Counting the residues in one period gives
\[
 \left|\delta_t-\frac D{\Lambda_J}
 \#\{0\le u<\Lambda_J:u\equiv b\bmod D,\ h_J(u)=t\}\right|
 \le D\sum_{q>J} M_q^{-1}\le\frac{D}{2^{J+1}} \qquad(J\ge2).
\]
The last bound uses \(M_q\ge 2^{q+1}\). The same approximation
holds for \(\Delta_t\) with \(h_J(u)\ge t\).

\section{Fluctuations of the one-omission sum}\label{sec:error}

The error in \eqref{eq:sum} has a definite sign. It is usually about
half the logarithm in \eqref{eq:error}, but every proportion of this
logarithm occurs along subsequences. Here \(X\) is a positive integer and \(T(1)=0\).

\begin{theorem}\label{th:discrep}
For every \(X\ge1\),
\[
 E(X)\ge4\mu-2>0,
\]
with equality only at \(4\). On any fixed arithmetic progression
the set of limit points of \(E(X)/\log_2 X\) is \([0,1]\).
\end{theorem}
\begin{proof}
Writing a missing floor as zero, the exceptional floor and
those at \(q=1,2\) in \eqref{eq:sum} have total loss
\[
  \frac X2-\left\lfloor\frac{X+3}6\right\rfloor
  -\left\lfloor\frac X4\right\rfloor
  -\left\lfloor\frac{X-1}{12}\right\rfloor .
\]
This is periodic modulo \(12\), zero for \(X\equiv4\) and at
least \(1/2\) otherwise. Every remaining loss is nonnegative, and
\(4\mu-2=4\sum_{q\ge3}1/M_q<1/2\) by a geometric series.
If \(X\equiv4\bmod12\), each positive multiple of \(M_q\)
counted at \(q\ge3\) is a multiple of \(4\) at most \(X-2\),
hence at most \(X-4\). This gives a loss of at least \(4/M_q\),
strictly greater when \(X>4\) and \(q>X\). Also \(T(4)=2\).

Let \(J=\lfloor\log_2 X\rfloor\). Only limit points in \([0,1]\)
are possible by \eqref{eq:error}. The loss at \(q\le J\) is
\[
 \frac{(X+1-q)\bmod M_q+q-1}{M_q}.
\]
It is bounded uniformly, and all other contributions together are
\(O(1)\). We use the elementary divisor bound
\(\tau(n)=n^{o(1)}\). Indeed, for each \(\eps>0\),
\(v+1\le p^{\eps v}\) for all sufficiently large primes \(p\),
and a fixed factor per remaining prime suffices.

First take \(X=4\cdot2^N\), \(L=\lceil2\log_2 N\rceil\).
Except for \(N^{o(1)}\) indices \(q\le N\), we have
\(L\le r=N\bmod q<q-L\), since every exception divides some
\(N+j\) with \(|j|\le L\). Then \(X\bmod M_q=4\cdot2^r>q-1\).
Each such loss is \(O(2^{-L})\), giving \(E(X)=N^{o(1)}\).

For the other extreme put \(N=h^2\) and
\[
 X=4\left(2^N-\sum_{i=1}^{h-1}2^{ih}\right).
\]
From \(q\le N\) discard \(q\le h\), divisors of \(N+j\)
for \(1\le j\le h\), and divisors of \(ih+j\) for
\(1\le i<h,\ 1\le j\le L\). This costs \(N^{1/2+o(1)}\) indices.
Reduce all exponents modulo \(q\). The positive term has exponent
less than \(q-h\), whereas for \(i=\lfloor(q-1)/h\rfloor\) the
negative term has exponent at least \(q-h\). All reduced exponents
are at most \(q-L\) for large \(h\). Thus \(X/4\) has a negative
representative of magnitude at most \(h2^{q-L}\) modulo \(2^q-1\).
The loss is at least \(1-O(h2^{-L})\). Hence
\(E(X)=\log_2 X+O(N^{1/2+o(1)})\).

Finally \(E(X+d)-E(X)\le\mu d\) for \(d\ge0\). Move the low
cutoffs forward and the high ones backward by bounded distances
to reach the prescribed progression. For \(0<c<1\) take the first
upward crossing of \(c\log_2 X\) on the progression after each
sufficiently large low cutoff. The overshoot is bounded.
\end{proof}

\subsection{A normal law for the error}

\begin{theorem}\label{th:clt}
Choose \(X\) uniformly from the positive integers up to \(Y\)
in any fixed arithmetic progression. For \(J=\lfloor\log_2 Y\rfloor\),
as \(Y\to\infty\),
\[
 \mathbb E E(X)=J/2+O(1),\qquad
 \operatorname{Var} E(X)=J/6+O(1),\qquad
 \frac{E(X)-J/2}{\sqrt{J/6}}\ \Longrightarrow\ \mathcal N(0,1).
\]
\end{theorem}
The lower half of the indices \(q\) gives the variance of independent
uniform fractions. In the upper half, adjacent fractions are correlated
as for successive iterates of the doubling map. In proving normality
we approximate the fractions by functions of short blocks of binary
digits and use the dependency graph method \cite{janson}.

\begin{proof}
Split the progression into residue classes modulo the least common
multiple of its step and \(6\). It suffices to prove the assertions
on each class, since the conditional means then differ by \(O(1)\).
Write \(X=a+DZ\), with \(6\mid D\) and \(Z\) uniform on an interval
of nonnegative integers of length \(\asymp Y\). Constants can depend
on the progression. Put
\[
  B(x)=\{x\}-1/2,\qquad
  G_q=B((X+1-q)/M_q).
\]
For \(X\ge J\), \eqref{eq:sum} gives
\[
 E(X)=J/2+\sum_{q\le J}G_q+b_Y+X\sum_{q>J}M_q^{-1}
\]
with \(b_Y=O(1)\), since the exceptional loss is constant and
\(\sum(q-1)/M_q<\infty\). The right side differs from \(E(X)\)
by \(O(J)\) on \(X<J\). This affects first and second moments
by \(O(J^3/Y)\) at most.

\emph{Mean and variance.}
The period of \(G_q\) in \(Z\) is \(m_q=M_q/\gcd(D,M_q)\).
Over a period the argument modulo one runs over an equally spaced
grid. Hence
\[
  \mathbb E G_q=O(2^{-q}+2^{q-J}),\qquad
  \operatorname{Var}G_q=1/12+O(2^{-q}+2^{q-J}),
\]
where the second error in each estimate allows for an incomplete
period. This proves the mean assertion. Subtracting its period mean
from \(G_p\) gives partial sums \(O(M_p)\). The total variation
of \(G_q\) on the sample is \(O(1+Y/M_q)\). Summation by parts gives
\begin{equation}\label{eq:decay}
   |\operatorname{Cov}(G_p,G_q)|\ll 2^{p-q}\qquad(p<q\le J).
\end{equation}
The same calculation with the bounded linear tail, of bounded
variation, gives \(O(2^{p-J})\) for its covariance with \(G_p\).
Its effect on the variance is therefore \(O(1)\). Also
the pairs \(p\le J/2<q\) have total contribution \(O(1)\).

For \(p<q\le J/2\), average over a full common period with error
\(O(M_p M_q/Y)\), summable to \(O(1)\) over the pairs.
Conditionally on the residue of \(Z\) modulo \(g=\gcd(m_p,m_q)\)
the two coordinates are independent by the Chinese remainder theorem.
Their conditional means differ from their period means by
\(O(g/m_i)\) for \(i=p,q\), again by the grid estimate. Since
\(g\le M_{\gcd(p,q)}\) and \(2\gcd(p,q)\le q\), their product
is \(O(2^{-p})\). Thus the total contribution of this range is
\(O(1)\), using \eqref{eq:decay} and
\(\sum_{p<q}\min(2^{-p},2^{p-q})<\infty\).

For \(J/2<p<q\le J\), replacing \(G_i\) by \(B(X/2^{i+2})\)
costs \(O(2^{J-2i}+i2^{-i})\) in mean absolute error. Indeed the
arguments differ by this amount. Within the sample, the fraction
of grid points within distance \(u\) of a jump is \(O(u+2^{-i})\),
including the final incomplete period. Indeed, if the sample
has length \(N\) and this grid has period \(m\), there are at most
\(\lceil N/m\rceil(2mu+2)\) such points. Here \(m\asymp_D 2^i\)
and \(m\ll_D N\), which gives the asserted bound after division by \(N\).
Averaging the two dyadic functions over the larger period and
comparing the grid with the integral now gives
\[
 \operatorname{Cov}(G_p,G_q)
 =\int_0^1 B(2^{q-p}v)B(v)\,dv+
    O(2^{J-2p}+p2^{-p}+2^{q-J}).
\]
Here the Riemann sum error is \(O(2^{-p})\) by the total variation
\(O(2^{q-p})\) of the product. Splitting at multiples of
\(2^{p-q}\) gives the integral \(2^{p-q}/12\). The error is also
\(O(2^{p-q})\) by \eqref{eq:decay}. Taking the geometric mean of
the two bounds gives a summable error of total size \(O(1)\).
Including the diagonal and both orders of the pairs gives
\[
 \operatorname{Var} E(X)
   =J/12+2(J/2)\sum_{j\ge1}2^{-j}/12+O(1)=J/6+O(1).
\]

\emph{Normality.}
Let \(w=\lceil6\log_2 J\rceil\). Discard \(q<J/\log J\)
and those remaining indices with \(|iq+2-J|\le2w\) for some
positive integer \(i\). There are \(O((\log J)^2)\) of the latter,
since \(i=O(\log J)\). By \eqref{eq:decay} the centered sum of
the discarded variables has mean square \(o(J)\).
Restrict \(Z\) to whole aligned blocks of length \(2^{J-w}\)
in its interval. The proportion removed is \(O(2^{-w})\),
with cost \(O(J^2 2^{-w})\) in second moments. The bottom \(J-w\)
bits of \(Z\) are now independent fair bits.

Use
\[
  1/M_q=\sum_{i\ge1}2^{-iq-2}.
\]
For each retained \(q\), approximate the argument of \(G_q\)
modulo one by
\[
 D\sum_{\substack{i\ge1\\iq+2<J-2w}}
 \frac{\lfloor 2^w\{Z/2^{iq+2}\}\rfloor}{2^w}.
\]
The phase error is \(O((\log J)2^{-w})\), including the shift
\((a+1-q)/M_q\) and the tail starting above \(J+2w\).
At least one block of \(w\) digits occurs in this sum, and for
the same \(q\) all its blocks are disjoint. The sum before
multiplication by \(D\) is therefore uniform modulo one on the
grid of mesh \(2^{-w}\). Multiplication by \(D\) gives the uniform
measure on its image, with mesh \(\gcd(D,2^w)2^{-w}\).
A crossing requires a grid value within the phase error of an integer,
so its probability is \(O_D((\log J)2^{-w})\). By Cauchy's inequality
the summed approximation error has mean square
\(O(J^2(\log J)2^{-w})=o(1)\).

Connect two approximating variables if their bit sets intersect.
Two collections with no connecting edge are independent. The
maximum degree is \(O((\log J)^3)\), since an edge requires
\(|ip-jq|<w\) for some \(i,j=O(\log J)\).
For completeness, in the \(\ell\)-th moment of their centered sum
regard repeated entries of an ordered tuple as connected. Tuples
with an isolated entry contribute zero. Those with \(b\) connected
components number at most
\(O_\ell(J^b(1+\log J)^{3(\ell-b)})\), by choosing one root per
component and then following a spanning forest. Since the variables
are bounded, a tuple with no singleton and some component of size
at least three has \(b\le(\ell-1)/2\) and contributes negligibly
even after summing. Only pair components can contribute at scale
\(J^{\ell/2}\). For each pairing, summing the products of the
covariances without any restriction between pairs gives the variance
of the sum to the power \(\ell/2\). In a nonzero product of
covariances the entries of each pair are connected. An edge between
pairs then leaves fewer than \(\ell/2\) components. These extra
terms are negligible.
The variance is \(J/6+o(J)\) by the mean square comparisons.
Thus after normalization we obtain the Gaussian moments, zero in
odd degree and \((\ell-1)!!\) in even degree. These determine the
normal distribution. The discarded terms and the centering change
are negligible at scale \(\sqrt J\), proving the claim.
\end{proof}

\begin{remark}\label{rem:digits}
For unrestricted cutoffs the bounded term in the mean reflects
the classical fluctuation of binary digit sums
\cite{trollope,delange}. Write \(s_2(X)\) for the number of ones
in the binary expansion. More precisely,
\[
 \mathbb E E(X)-\mathbb E s_2(X)
   =-\frac7{12}+\sum_{q\ge1}\frac{q-3/2}{M_q}+O(Y^{-1/2}).
\]
Here is a direct comparison. Put
\(\psi(v)=1/2-\{v\}(1-\{v\})/(2v)\) for \(v>0\).
For \(Y\) integral, summing over complete periods and the remaining
\(r=Y\bmod m\) terms gives
\[
  \mathbb E\{X/m\}=\psi(Y/m)-1/(2m)+r/(mY).
\]
The mean loss at \(q\le J\) is therefore
\(\psi(Y/M_q)+(q-3/2)/M_q+O(q/Y)\). Indeed the loss exceeds
\(\{X/M_q\}\) by one exactly when \(X\ge M_q\) and
\(X\bmod M_q<q-1\). Beyond \(J\) this correction vanishes and
the sum of the omitted \(O(q/M_q)\) terms is \(O(J/Y)\).

Use \(s_2(X)=\sum_{h\ge1}\{X/2^h\}\), obtained by summing the
floors bit by bit. Replacing \(M_q\) by \(2^{q+2}\) in \(\psi\)
costs \(O(\min(2^q/Y,2^{-q}))\). The first bound follows from
the definition, the second from boundedness of \(v\psi'(v)\)
between successive integers and continuity. This sums to
\(O(Y^{-1/2})\). The remainders \(r/(mY)\) sum to \(O(J/Y)\)
on each side. The two missing dyadic \(\psi\)-terms contribute
\(-1+O(1/Y)\), the dyadic grid corrections contribute \(1/2\),
and the exceptional floor has mean loss \(-1/12+O(1/Y)\).
\end{remark}

\begin{corollary}\label{cor:joint}
Under the sampling of Theorem~\ref{th:clt},
\[
 \mathbb E s_2(X)=J/2+O(1),\qquad
 \operatorname{Var}s_2(X)=J/4+O(1),\qquad
 \operatorname{Cov}(E(X),s_2(X))=J/8+O(1).
\]
Moreover,
\[
  \frac1{\sqrt J}
  \begin{pmatrix} E(X)-J/2\\ s_2(X)-J/2\end{pmatrix}
  \ \Longrightarrow\
  \mathcal N_2\left(0,\begin{pmatrix}1/6&1/8\\1/8&1/4\end{pmatrix}\right).
\]
\end{corollary}
\begin{proof}
Use \(\sum_{h\le J}B(X/2^h)\) for the centered digit sum up to the
bounded linear tail. The grid mean at each \(h\) is
\(O(2^{-h}+2^{h-J})\), giving the asserted expectation on summing.
The grid calculation for two dyadic variables
now applies throughout the range. Their covariance is
\(2^{-|h-j|}/12\) with total error \(O(1)\) over the pairs, using
\eqref{eq:decay} as before. Thus the variance is \(J/4+O(1)\).
For a mixed pair \(q,h\le J/2\) the gcd of the two periods is at
most four. The complete-period calculation gives total \(O(1)\)
in this range, including the incomplete-period errors. Pairs
straddling \(J/2\) again cost \(O(1)\) by summation by parts.
For \(q,h>J/2\) the dyadic integral gives the main term
\(2^{-|q+2-h|}/12\) with total error \(O(1)\) by the same
geometric-mean bound as in the theorem. The sum is \(J/8+O(1)\).
In the normal approximation retain the same range of indices
for both coordinates. Each added dyadic variable needs only one
\(w\)-digit block, just below \(h\) in \(Z\), with multiplier \(D\).
For a fixed linear combination group the two summands at a common
index into one vertex, taking the union of their bit sets.
An intersection requires \(|ip-jq+e|<w\) for some
\(i,j=O(\log J)\) and \(e\in\{0,2,-2\}\).
The graph degree bound is unchanged. The displayed matrix has
determinant \(5/192>0\), so each nonzero linear combination has
variance asymptotic to a positive multiple of \(J\). The moment
argument applies after division by its standard deviation.
The zero combination is constant. The Cram\'er--Wold theorem now
gives the joint limit.
\end{proof}

\section{Compatible congruences and rare multiplicities}\label{sec:tails}

We return to progressions of lengths \(k\).
Fix \(x=k+1\equiv b\bmod D\), allowing \(D=1\). Compatibility will now
include this condition. First consider ordinary indices only. Let
\(\mathcal B(Y)\) be the largest size of a compatible subset of
\(\{1,\ldots,\lfloor Y\rfloor\}\).

For \(A\ge1\) recall \(\Lambda_A=\lcm(D,M_1,\ldots,M_A)\).
For a residue \(u\bmod\Lambda_A\) with \(u\equiv b\bmod D\) and a
unit \(a\bmod\Lambda_A\), let
\[
 f_A(u,a)=\max\bigl(\{1/d:1\le d\le A,\ da\equiv u\bmod M_d\}
                 \cup\{0\}\bigr).
\]
Write \(\langle\cdot\rangle_A\) for the average over these units and
put \(g(y)=-y\log y\) for \(y>0\), \(g(0)=0\). Set
\[
 b_A(u)=\langle f_A(u,a)\rangle_A,\qquad
 g_A(u)=\langle g(f_A(u,a))\rangle_A,\qquad
 \beta_A=\max_{u\equiv b\bmod D} b_A(u).
\]
We will use coherent choices \(u=(u_A)_{A\ge1}\) of the residues,
so \(u_{A+1}\) reduces to \(u_A\). We write \(u\) for each reduction
when the modulus is understood. Every finite choice extends, and
any sequence of coherent choices has a subsequence eventually
constant at each fixed level, by diagonal extraction.

Uniform measure on units reduces to uniform measure for each divisor,
by the Chinese remainder theorem. At a new multiplier \(d\), the
maximum changes only if there was no previous match. The eligible
units form at most one class modulo \(v=M_d/\gcd(d,M_d)\).
Thus the increments in \(b_A(u),g_A(u)\) are nonnegative and at most
\(1/(d\varphi(v)),(\log d)/(d\varphi(v))\), respectively.
Ordering the distinct prime divisors \(p_j\ge j+1\) gives
\(v/\varphi(v)\le1+\log_2 v\) by telescoping. Hence both limits
\(b_\infty(u),g_\infty(u)\) exist uniformly, with
\begin{equation}\label{eq:betaerror}
\begin{aligned}
 0\le b_\infty(u)-b_A(u)&\le\sum_{d>A}\frac{d+3}{M_d}
                      \le (A+5)2^{-A-1},\\
 0\le g_\infty(u)-g_A(u)&\le\sum_{d>A}\frac{(d+3)\log d}{M_d}.
\end{aligned}
\end{equation}
The second sum is at most \((A^2+7A+12)2^{-A-1}\).
Indeed \(\log d\le d\), \(M_d\ge2^{d+1}\) and
\(R(d-1)-R(d)=d(d+3)2^{-d-1}\) for
\(R(n)=(n^2+7n+12)2^{-n-1}\).
Define
\begin{equation}\label{eq:beta}
 \beta=\max_u b_\infty(u)=\lim_A\beta_A,\qquad
 \gamma=\max_{b_\infty(u)=\beta}g_\infty(u).
\end{equation}
The maxima exist by the subsequence property and uniform convergence.
We have \(0<\beta\le1\). For positivity take \(1\le d\le D\) with
\(d\equiv b\bmod D\), then \(u=d\) and \(a=1\) at \(A=d\).

\begin{lemma}\label{lem:compatible}
For \(Y\to\infty\),
\[
 \mathcal B(Y)=\frac{\beta Y}{\log Y}+
       (\beta+\gamma+o(1))\frac{Y}{\log^2 Y}.
\]
For each sufficiently large \(Z\), one compatible list attains
this estimate for the number of its members up to \(Y\), uniformly
for \(Z^{1/4}\le Y\le Z\).
\end{lemma}
\begin{proof}
The crucial identity is
\begin{equation}\label{eq:gcd}
  \gcd(M_i,M_q)=M_{\gcd(i,q)},
\end{equation}
by the Euclidean algorithm. If \(i<q\) are compatible then
\(M_{\gcd(i,q)}\mid q-i\). In particular a prime
\(p>\log_2(Y+4)\) divides at most one chosen index.

The number of integers up to \(Y\) supported on the smaller primes
is \(Y^{o(1)}\). To see this, put \(h=\pi(\log_2(Y+4))\).
The sum of their prime exponents is at most \(\lfloor\log_2 Y\rfloor\),
so their number is at most
\(\binom{\lfloor\log_2 Y\rfloor+h}{h}\).
Its logarithm is \(o(\log Y)\), by \(h=O(\log Y/\log\log Y)\)
and \(\binom{v}{h}\le(\mathrm{e}v/h)^h\).

There is a shorter bound for the smooth members of a compatible set.
Put \(H=\lfloor\log_2(Y+4)\rfloor+1\). For any such member above
\(H\), its least divisor above \(H\) is at most \(H^2\), by removing
one prime factor. No two members can share that divisor by
\eqref{eq:gcd}. Counting members at most \(H\) separately gives
at most \(H^2\) in all.

Let \(A=\lceil3\log_2\log Z\rceil\) and take \(Y\) in the indicated
range. For the upper bound we may take \(Z=Y\). Write each remaining
chosen index as \(q=dp\), with \(p\) its largest prime factor. The
primes are distinct. Fix a common solution \(u\). Since \(M_d\mid M_q\),
\(dp\equiv u\bmod M_d\). For \(A<d\le(\log Y)^3\), the number of such
primes is at most \(1+Y/M_d\) per \(d\), by counting the integers
\(dp\le Y\) in this class. For larger \(d\), use \(p\le Y/(\log Y)^3\).
Together these indices cost \(O(Y/\log^3Y)\).

Up to \(O_D(\log Z+A^2)\) primes, we can require
\(p>\log_2(Z+4)\) and \(p\nmid\Lambda_A\), since
\(\log\Lambda_A=O_D(A^2)\). Let \(P_u(Y)\) count such primes with
\(p\le Y f_A(u,p)\). To evaluate it we use the Siegel--Walfisz
theorem \cite[Corollary~11.21]{mv}. With
\(\operatorname{li}(z)=\int_2^z dt/\log t\), for each reduced class
\(a\bmod v\) it gives
\[
  \pi(z;v,a)=\frac{\operatorname{li}(z)}{\varphi(v)}
                +O(z/\log^7 z)
\]
uniformly for \(v\le(\log z)^{14}\). For larger \(v\) the same
estimate follows from \(\pi(z;v,a)\le1+z/v\) and
\(\varphi(v)\ge\sqrt{v/2}\) by the prime power formula.

Apply inclusion--exclusion to the events
\(dp\equiv u\bmod M_d,\ p\le Y/d\) for \(d\le A\).
Each nonempty intersection indexed by \(I\) either has no unit
solutions or gives one reduced class modulo
\(\lcm_{d\in I}(M_d/\gcd(d,M_d))\), up to \(z=Y/\max I\).
Use the estimate just proved in each case, removing the excluded
primes at the above cost per intersection. There are
\(2^A=O(\log^3Y)\) subsets. The main terms recombine into the unit
average of \(\operatorname{li}(Y f_A(u,a))\), interpreted as zero
at \(f_A=0\). Indeed, at a fixed unit the active intervals all
start at the same point, and the longest has this upper endpoint.
Expanding the logarithmic integral by two integrations by parts gives
\begin{equation}\label{eq:primecount}
 P_u(Y)= \frac{b_\infty(u)Y}{\log Y}+
 \frac{(b_\infty(u)+g_\infty(u))Y}{\log^2Y}
 +O_D(Y/\log^3Y).
\end{equation}
Here a nonzero value \(y=f_A(u,a)\) satisfies \(y\ge1/A\), so the
remainder is \(O(Yy(1+\log^2 y)/\log^3Y)\) before averaging.
We used \eqref{eq:betaerror} to pass to the limits. The estimate
is uniform in \(u\). Its implied constant need not be effective.

Conversely, for each counted prime take \(q=dp\) for the least
eligible \(d\). These choices give a single list through \(Z\).
For two of them \(\gcd(dp,d'p')=\gcd(d,d')\) since \(p,p'>A\).
Thus the residues agree modulo \(M_{\gcd(d,d')}\).
Also \(\gcd(M_{dp},\Lambda_A)=M_d\) for large \(Z\). In fact
\(\gcd(dp,j)=\gcd(d,j)\) for \(j\le A\), and the odd part of \(D\)
divides \(\lcm_{j\le A}M_j\) once \(A\) reaches the order of \(2\)
modulo that odd part. An extra power of two in \(D\) cannot increase
the gcd. This proves compatibility with \(x\equiv u\bmod\Lambda_A\).

Choose \(u\) attaining both maxima in \eqref{eq:beta} for the lower
bound. For the upper bound maximize \eqref{eq:primecount} over
\(u\). Necessarily \(b_\infty(u)\to\beta\) along maximizing choices.
Their \(\limsup g_\infty(u)\) is at most \(\gamma\), by extracting
a subsequence as above. Since \(b_\infty(u)\le\beta\), the two
bounds agree to the stated precision.
\end{proof}

\begin{lemma}[Cost of a compatible set]\label{lem:cost}
For any compatible set \(I\) of \(l\) ordinary indices at most \(J\),
\[
 \log_2\lcm_{q\in I} M_q
     =\sum_{q\in I}q+O\bigl(l\,\log^2(2J)\bigr).
\]
\end{lemma}
\begin{proof}
Insert moduli in increasing order. For each earlier index \(i<q\),
the gcd is \(M_g\) with \(g=\gcd(i,q)\) and \(M_g\le q-i\le J\).
The gcd with the accumulated lcm is the lcm of these gcds.
It divides the product over the \emph{distinct} \(g\le\log_2(J+4)\)
of \(M_g\). Its logarithm is \(O(\log^2(2J))\). Now
\(\log_2 M_q=q+O(1)\).
\end{proof}

\begin{lemma}[Avoiding unwanted indices]\label{lem:avoid}
Fix \(A\ge2\) such that the odd part of \(D\) divides
\(\lcm(M_1,\ldots,M_A)\), and let \(u\equiv b\bmod D\).
Let \(S\) be a finite set of indices \(q=dp>A\) with \(1\le d\le A\),
\(p\) prime and \(M_p>Ap\). Suppose the congruences
\(x\equiv u\bmod\Lambda_A\) and \(x\equiv q\bmod M_q\) for \(q\in S\)
have a common solution. Among the resulting integers
a proportion bounded below by an absolute positive constant satisfies
no other ordinary congruence with index \(q>A\), in the sense of
\eqref{eq:one}.
\end{lemma}
\begin{proof}
Exclude unselected \(q>A\) in increasing order. If \(q\) divides a
selected \(dp\), then \(p\mid q\) since \(d\le A<q\).
The congruence is impossible because \(0<dp-q<M_p\le M_q\).
Otherwise no index already used is a multiple of \(q\).
Let \(H\) be the lcm of the base modulus, all selected moduli and
all earlier exclusions. For the cyclotomic polynomial \(\Phi_e\),
\eqref{eq:gcd} gives
\[
  \gcd(H,M_q)\ \mid\
      4\prod_{\substack{e\mid q\\ e<q}}\Phi_e(2)
        =M_q/\Phi_q(2).
\]
Indeed each individual gcd divides this product, and so does their
lcm. The possible extra factor from \(D\) is covered as in
Lemma~\ref{lem:compatible}. In each retained class modulo \(H\)
the proportion lost is either zero or \(\gcd(H,M_q)/M_q\).
Equivalently, translate the lost points by \(jH\) for
\(0\le j<\Phi_q(2)\). The translates stay in the previous set
and are disjoint, since \(M_q\mid(j-j')H\) implies
\(\Phi_q(2)\mid j-j'\). At any fixed stage, translations change
counts on a finite interval by a bounded endpoint error.
This is the counting argument used in the certificate.

For \(q>1\), \(\Phi_q(2)>1\), since every primitive \(q\)-th root
of unity has distance greater than one from \(2\). M\"obius inversion
of the cyclotomic factorization gives
\[
 \Phi_q(2)\ge 2^{\varphi(q)}\prod_{d\ge1}(1-2^{-d})
       \ge 2^{\varphi(q)}/4.
\]
For the last inequality use \(\prod_{d\ge2}(1-2^{-d})
\ge1-\sum_{d\ge2}2^{-d}\). Also \(\varphi(q)\ge\sqrt{q/2}\)
by the prime power formula. Consequently
\(\prod_{q\ge2}(1-1/\Phi_q(2))>0\). This product bounds below
the surviving fraction at every finite stage. For finitely many
indices the cutoff changes only finitely many integers. The tail
bound \eqref{eq:trunc}, on the fixed progression obtained before
the exclusions, gives the assertion on passing to the limit.
\end{proof}
\begin{proposition}[Exact support on a progression]\label{prop:levels}
Choose \(A\ge2\) covering the odd part of \(D\) as in
Lemma~\ref{lem:compatible}. For each \(u\bmod\Lambda_A\) above
\(b\bmod D\), let \(t_0(u)=h_A(u)\) count the congruences holding
at \(u\) among the exceptional class and \(1\le q\le A\).
Then \(\delta_t>0\) exactly for the integers
\(t\ge\min_u t_0(u)\). Below that minimum there are only finitely
many occurrences on the progression.
\end{proposition}
\begin{proof}
Fix \(u\). Beyond \(x=A\) there are already \(t_0(u)\) hits.
To obtain precisely this number, use the exclusion argument of
Lemma~\ref{lem:avoid} with empty selection. To obtain any larger
\(t\), take the least \(d>A\) for which
\(d\equiv u\bmod\gcd(M_d,\Lambda_A)\). Such an index exists by
taking a large integer congruent to \(u\bmod\Lambda_A\).
The two congruences \(x\equiv u\bmod\Lambda_A\) and
\(x\equiv d\bmod M_d\) have a common solution. Fix its residue
modulo \(\Lambda_d\). No intermediate index \(A<q<d\) is possible
by minimality, so the fixed count increases by exactly one.
Repeat as many times as required. Apply Lemma~\ref{lem:avoid}
with empty selection at the final cutoff.
Thus all \(t\ge t_0(u)\) have positive relative density in this
class. Minimize over the finitely many \(u\).
\end{proof}

For example, on \(x\equiv3\bmod14\) no individual congruence in
\eqref{eq:one} is forced. Yet for \(x>3\), either \(x\equiv3\bmod28\)
or \(x\equiv17\bmod28\). The first gives a hit at \(q=3\), the
second at \(q=1\). Taking \(A=3\) and \(u=3\bmod84\) gives
\(t_0(u)=1\). Thus the support starts at one.

\begin{proof}[Proof of Theorem~\ref{th:dist}]
The mean and existence of densities follow from \eqref{eq:sum}
and \eqref{eq:trunc}. For global positivity, take
\(D=1,\ A=2,\ u=3\bmod12\) in Proposition~\ref{prop:levels}.
This precludes both ordinary indices \(1,2\) and the exceptional class.

For the upper bound on \(\Delta_t\), discard indices \(q>J=t^3\)
at a cost \(O_D(2^{-J})\). At least \(t-1\) ordinary indices must
remain whenever \(C\ge t\) outside that exceptional set. In any
compatible list \(q_1<\cdots<q_{t-1}\), we have \(i\le \mathcal B(q_i)\).
By Lemma~\ref{lem:compatible} this implies
\begin{equation}\label{eq:inverse}
 q_i\ge\frac{i}{\beta}
 \left(\log i+\log\log i-\log\beta-1-\gamma/\beta+o(1)\right).
\end{equation}
Indeed, substitute the right side with the last term replaced by
\(\pm\eps\) in the lemma. The resulting counts are
\(i\pm(\eps+o(1))i/\log i\). The lower estimate on \(q_i\) is
uniform over the lists. Summing it gives at least the expression in
\eqref{eq:tail}, since
\[
 \sum_{2\le i<t}i\log i=\frac{t^2}{2}\left(\log t-\frac12+o(1)\right),
 \quad
 \sum_{2\le i<t}i\log\log i=\frac{t^2}{2}(\log\log t+o(1))
\]
by integral comparison. There are at most \(J^{t-1}\) lists.
Each costs at most \(D\) divided by its lcm in relative density.
The error in Lemma~\ref{lem:cost} and the logarithm of the number
of choices are \(O(t\log^2 t)=o(t^2)\). The discarded tail is
negligible, proving the required lower bound on \(-\log_2\Delta_t\).

For the reverse inequality take \(Z=t^2\) in the simultaneous list
of Lemma~\ref{lem:compatible}. The class modulo \(\Lambda_A\)
fixes all \(q\le A\) and the exceptional class, since \(6\mid M_2\).
Let \(t_0\le A+1\) be the number of these hits beyond their finite
cutoffs. For \(t^{3/4}\le i\le t\), both test values used to invert
the counting function lie in \([Z^{1/4},Z]\). Hence \eqref{eq:inverse}
holds with equality up to the uniform \(o(1)\) in parentheses.
The earlier indices contribute \(O(t^{3/2}\log t)=o(t^2)\) in total.
Select the first \(t-t_0\) indices. Their progression has relative
density at least \(D/(\Lambda_A\prod_{i\le t-t_0}M_{q_i})\).
All selected primes satisfy \(M_p>Ap\) for large \(t\), and
\(\log\Lambda_A=O_D(A^2)=o(t^2)\). Thus Lemma~\ref{lem:avoid}
retains a fixed positive fraction with exactly \(t\) hits.
Summing the indices as before gives the required upper bound on
\(-\log_2\delta_t\). Since \(\delta_t\le\Delta_t\), this proves
both expansions.
\end{proof}

\subsection{Ratios of consecutive probabilities}

An estimate of the logarithm with error \(o(t^2)\) cannot simply
be differenced. We obtain a separate estimate for consecutive levels.
Define
\[
  y_t=\frac{t}{\beta}
  \left(\log t+\log\log t-\log\beta-1-\gamma/\beta\right).
\]
\begin{theorem}\label{th:ratio}
On each fixed progression, as \(t\to\infty\),
\[
 \delta_t\sim\Delta_t,\qquad
 -\log_2\frac{\delta_{t+1}}{\delta_t}
 = y_t+o(t),\qquad
 -\log_2\frac{\Delta_{t+1}}{\Delta_t}
 = y_t+o(t).
\]
\end{theorem}
\begin{proof}
Let \(S_t\) be the relative mean of \(\binom Ct\).
By \eqref{eq:moment}, it is the sum over compatible sets \(I\) of
\(t\) distinct indices, possibly including the exceptional index,
of the weights
\[
   w(I)=D/\lcm(D,M_i:i\in I).
\]
Delete the largest ordinary index \(q\) of a set of size \(t+1\).
We first prove the equivalence without any prime estimates.
We have \(q\ge t\), allowing for the exceptional class.
The gcd with all earlier ordinary moduli divides the product
of at most \(\lfloor\log_2 q\rfloor\) distinct gcds, each at most
\(q\), as in Lemma~\ref{lem:cost}. Including the base and the
exceptional modulus costs at most another \(6D\). For \(q\ge256\),
the ratio of weights before and after deletion is at most
\[
  6D\,q^{\lfloor\log_2 q\rfloor}/M_q\le 6D(3/4)^q.
\]
Indeed \(2j(j+1)\le2^j\) for \(j=\lfloor\log_2 q\rfloor\ge8\)
and \(2\le(3/2)^2\). Each remaining set has at most one extension
for each \(q\), so \(S_{t+1}\le24D(3/4)^t S_t\) for \(t\ge256\).
The pointwise binomial inequalities give
\(\delta_t\le\Delta_t\le S_t\le\delta_t+(t+1)S_{t+1}\).
By Proposition~\ref{prop:levels}, these quantities are positive
eventually. This proves \(\delta_t\sim\Delta_t\sim S_t\) and
\[
 \Delta_{t+1}\le 24D(t+1)(3/4)^t\Delta_t
\]
for all sufficiently large \(t\). This last inequality follows by
subtracting \(\delta_t\ge(1-24D(t+1)(3/4)^t)\Delta_t\).

In fact one can obtain the order of the logarithm of the tail
without a prime number theorem in progressions. By the divisor
argument above and Chebyshev's upper bound,
\(\mathcal B(Y)\ll Y/\log Y\). Thus the deleted index is at least
\(c t\log t\) eventually for some absolute \(c>0\). Iterating the
preceding comparison from \(\lceil t/2\rceil\) gives
\(-\log\Delta_t\gg t^2\log t\).
Conversely put \(F=(D+1)D\lcm(M_1,\ldots,M_{2D})\).
Chebyshev's lower bound supplies \(t\) primes above \(D\) in a
single class modulo \(F\) below \(C_D t\log t\), by pigeonholing.
For a common \(1\le d\le 2D\) they satisfy \(dp\equiv b\bmod D\).
The indices \(dp\) are compatible since
\(\gcd(dp,dp')=d\) for distinct primes and \(M_d\mid F\).
Their simultaneous occurrence gives
\(-\log\Delta_t\ll_D t^2\log t\) by the product bound for the modulus.
The point probabilities have the same order of logarithm.

For the sharp estimate, \(q\ge y_t-o(t)\) uniformly by \eqref{eq:inverse}. The ratio
of its weight to the weight after deletion is at most
\(2^{-q+O_D(\log^2(2q))}\), by the proof of Lemma~\ref{lem:cost}.
For a fixed remaining set and \(q\) there is at most one extension.
Summing the geometric bound gives
\[
 S_{t+1}\le S_t\,2^{-y_t+o(t)}.
\]

We show that sets accounting for \(1-o(1)\) of the weight of \(S_t\)
can be extended at a cost of at most \(y_t+o(t)\) in the logarithm.
We may restrict to sets with
\begin{equation}\label{eq:popular}
     \sum_{q\in I,\ q\ne *}q\le -\log_2 S_t+t^{3/2}.
\end{equation}
Indeed, for sets with largest index exceeding \(t^3\) the total
weight is at most \(\sum_{q>t^3}D q^{t-1}/M_q=o(S_t)\) by
Theorem~\ref{th:dist}. For the rest the logarithm of the number of
choices and the error in the cost estimate are \(O_D(t\log^2 t)\),
absorbed by \(t^{3/2}\).

Take any common solution \(u\) of a retained set and put
\(B=b_\infty(u),\ G=g_\infty(u)\).
The proof of Lemma~\ref{lem:compatible} gives an upper bound
\eqref{eq:primecount} with its error for the number of its ordinary
indices at most \(Y\), uniformly in \(u\). We must have \(B\ge\beta/2\)
for large \(t\). Otherwise the leading-order inversion with
\(\beta/2\) would give a sum at least
\((1/\beta-o(1))t^2\log t\), contrary to \eqref{eq:popular}.
We may thus invert uniformly with \(B,G\) in place of
\(\beta,\gamma\) and sum as in \eqref{eq:inverse}. Comparing with
\eqref{eq:popular} gives
\[
 \frac{\log t+\log\log t-\log B-3/2-G/B}{B}
 \le \frac{\log t+\log\log t-\log\beta-3/2-\gamma/\beta}{\beta}+o(1).
\]
Since \(B\le\beta\), first \(B\to\beta\), then
\(\limsup G\le\gamma\) by compactness. The inequality now forces
\((\beta-B)\log t=o(1)\) and \(G=\gamma+o(1)\).

Fix \(\eps>0\). By \eqref{eq:primecount} with \(Z=t^2\) there are
\(t+(\beta\eps+o(1))t/\log t\) eligible primes through \(y_t+\eps t\),
meaning \(p\le(y_t+\eps t) f_A(u,p)\).
Discard primes \(\le t^{3/4}\). At most \(t+O(\sqrt t\log t)\)
larger primes divide the old indices, since any index containing
two of them exceeds \(t^{3/2}\), the sum in \eqref{eq:popular}
is \(O(t^2\log t)\), and each index is at most \(t^3\).
Take a remaining prime and its least eligible multiplier \(d\).
Then \(q=dp\) extends the old set. For each old ordinary index \(i\),
\(\gcd(q,i)=\gcd(d,i)\), and agreement with \(u\) modulo \(M_d\)
ensures compatibility. The base condition follows as in
Lemma~\ref{lem:compatible}, as does any exceptional condition
since \(6\mid\Lambda_A\).
The weight of this extension is at least \(w(I)/M_q\).
Each extended set has at most \(t+1\) preimages, so
\[
  S_{t+1}\ge\frac{1-o(1)}{t+1} S_t\,2^{-y_t-\eps t-2}.
\]
Letting \(\eps\to0\) proves the matching estimate. The fixed progression enters all estimates before the limit
in \(t\). The two claimed ratios follow from \(\delta_t\sim\Delta_t\sim S_t\).
\end{proof}

\begin{corollary}\label{cor:peak}
On any fixed progression, conditional on \(C(k)\ge t\), the largest
ordinary index lies within \(\eps t\) of \(y_t\) except on a set
of conditional relative density at most \(2^{-\eps t+o(t)}\)
as \(t\to\infty\), for each fixed \(\eps>0\).
\end{corollary}
\begin{proof}
For \(t\ge2\) at least \(t-1\) hits are ordinary. By
\eqref{eq:inverse} the largest index is at least \(y_{t-1}-o(t)\),
which exceeds \(y_t-\eps t\) eventually. For the upper bound, each
exception has a compatible \(t\)-set containing such a largest index.
Deleting it as above and summing over \(q>y_t+\eps t\) gives the
bound \(S_{t-1}2^{-y_t-\eps t+O_D(\log^2t)}\) before division by
\(\Delta_t\). Use Theorem~\ref{th:ratio} and \(y_t-y_{t-1}=o(t)\).
Any property of the entire finite set of hits has a relative
density. Restrict the set to the exceptional class and \(q\le J\).
The resulting test is eventually periodic, and \eqref{eq:trunc}
bounds the upper density of disagreement. This also gives existence
of the conditional densities since \(\Delta_t>0\).
\end{proof}

\section{Formal verification}\label{sec:verify}

The Lean~4 development counts pairs consisting of a positive
integer and a strictly increasing list of positive indices. The
weights are rational. Xu's earlier formalization \cite{xu} proves
existence for the starting integers of the \(r=2,\ 4\mid k\)
family in Proposition~\ref{prop:one}. The present development uses
its own definitions. Table~\ref{tab:analysis} identifies the
statements that were formalized. A certificate for a conclusion
does not certify every intermediate step of its written proof.

Lean~4.33.1 checked the 336 local modules in 60 packages, and
\texttt{leanchecker} replayed all 336. The verification script checked the
hashes of the fixed statements, ran 165 type comparisons and audited
the axioms of every local declaration. It permitted only propositional
extensionality, classical choice and quotient soundness. The Lean
sources are not included in this preprint.
We trust the pinned libraries, including
\href{https://github.com/leanprover-community/mathlib4/tree/0df444a360eaa60ab8c11dca51a86af692955474}{Mathlib at \texttt{0df444a3}}.

\begin{table}[htbp]
\caption{Selected declarations in the Lean development.}
\label{tab:analysis}
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Lean declaration&Statement\\
\midrule
\texttt{TUZCount.progression\_count}&The count in \eqref{eq:one}\\
\texttt{TUZMean.exactSum}, \texttt{TUZMean.logError}&The sum in \eqref{eq:sum} and the bounds in \eqref{eq:error}\\
\texttt{TUZMean.average}, \texttt{TUZIrrational.mean}&The mean and its irrationality\\
\texttt{TUZDensity.truncation}&The tail estimate \eqref{eq:trunc}\\
\texttt{TUZDensity.distribution}&The probability law on each progression\\
\texttt{TUZFactorial.moments}&Ordered factorial moments in \eqref{eq:moment}\\
\texttt{TUZFluctuation.discrepancy}&The minimum and limit points in Theorem~\ref{th:discrep}\\
\texttt{TUZDigitMean.comparison}&The constant and remainder in Remark~\ref{rem:digits}\\
\texttt{TUZJointMoments.jointMoments}&Means, variances and mixed covariance\\
\texttt{TUZCLT.fluctuations}&The scalar normal law in Theorem~\ref{th:clt}\\
\texttt{TUZJointCLT.corollary}&The joint limit in Corollary~\ref{cor:joint}\\
\texttt{TUZSW.compatible}&The uniform estimates of Lemma~\ref{lem:compatible}\\
\texttt{TUZCost.cost}&The least common multiple in Lemma~\ref{lem:cost}\\
\texttt{TUZSieve.avoidance}&The exclusion bound of Lemma~\ref{lem:avoid}\\
\texttt{TUZSupport.support}&The finite test in Proposition~\ref{prop:levels}\\
\texttt{TUZSupport.fullSupport}&Positive density of every level for \(D=1\)\\
\texttt{TUZSW.distribution}&Both logarithmic expansions in \eqref{eq:tail}\\
\texttt{TUZRatio.equivalent}&The equivalence \(\delta_t\sim\Delta_t\)\\
\texttt{TUZSW.consecutive}&The ratios in Theorem~\ref{th:ratio}\\
\texttt{TUZPeak.concentration}&The largest index in Corollary~\ref{cor:peak}\\
\bottomrule
\end{tabular}
\end{table}

The distribution files use \(2\le k<X\) and \(k+1\equiv b\bmod D\).
They retain the exceptional class and the strict cutoff \(q<k+1\).
In \eqref{eq:moment} they use \(X+1\) as exclusive endpoint and
count unordered sets with the factor \(d!\). The leading coefficient
for a sum restricted to the progression uses \(\lcm(D,M_i:i\in I)\).
The relative moment multiplies this coefficient by \(D\).
In the error files the progression selects \(X\) and the sum includes
every length up to \(X\). The proof of the limit points uses different
extremal sequences. For Remark~\ref{rem:digits} the certificate gives an absolute error
at most \(1000/\sqrt Y\) for all integers \(Y\ge2\).

It uses \(P_m(x)=r-r^2/m\), \(r=x\bmod m\), and telescopes
\[
 P_m(x)-P_m(x+1)=2B(x/m)+1/m.
\]
The graph certificate uses Stein's method
with estimates adapted from Tan \cite{tan}, independently of the
moment proof in Section~\ref{sec:error}. It takes
\(K=\lfloor\log_2 J\rfloor+1\) and \(w=6K\), retaining \(q\ge w\)
with \(Kq>J\) and no endpoint \(iq+2\), \(1\le i\le K\),
in \([J-2w,J+2w]\). The complete blocks have length \(2^{J-w}\)
in the progression parameter. Only on these blocks are uniform
independent bits used. Each vertex combines the approximation to
\(G_q\) with the dyadic term of denominator \(2^{q+2}\).
Scalar convergence for every nonzero linear combination yields
weak convergence to the stated bivariate Gaussian by characteristic
functions.

The proposition \texttt{TUZConditional.SmallSW} states the prime-counting
estimate used to prove Lemma~\ref{lem:compatible}. A single constant
\(C\) bounds the error by \(CX/(\log X)^7\) for all sufficiently large
real \(X\), all \(1\le q\le(\log X)^{14}\) and all reduced residues
modulo \(q\). The definitions of the prime count and
the logarithmic integral follow \cite{countlean}.
The verification imports 35 modules adapted from
Arithmetica4 \cite{arith4}. Its Siegel--Walfisz theorem with
\(A=14\) gives error at most \(CX\exp(-c\sqrt{\log X})\), with
\(c>0\). For \(t=\sqrt{\log X}\), the limit
\(t^{14}\exp(-ct)\to0\) gives the required saving of
\((\log X)^{-7}\). Reducing an integer residue to its least
nonnegative representative preserves coprimality and the prime
count up to and including \(X\). This proves
\texttt{TUZSW.smallSW}. Applying \texttt{TUZAsymptotic.fromPrimes}
and \texttt{TUZConsecutive.fromPrimes} to this theorem yields the
two logarithmic expansions and both limits in Theorem~\ref{th:ratio}
without any prime-counting hypothesis. In the latter limits we subtract
\(y_t\) and divide by \(t\).

Here is the alternate extension argument used in that reduction.
Fix the progression and \(\eps>0\), put \(c=\eps/128\),
and take \(t\) sufficiently large. Write \(I\) for the ordinary
part of a compatible \(t\)-set, so \(t-1\le |I|\le t\).
Choose any common solution \(u\) of the full set, including the
exceptional condition if present. Let \(F_t\) denote the expression
in \eqref{eq:tail} with the \(o(1)\) omitted. Suppose that
\(\sum_{j\in I}j\le F_t+ct^2/8\). For some \(\sqrt t<i<t\), at least \(i\) ordinary
indices lie below or at \(\lfloor y_i+ci\rfloor\). Otherwise summing
these lower bounds for the ordered indices adds
\((c/2+o(1))t^2\) to the main term, even allowing one exceptional
index. Write \(S=\log\lfloor y_i+ci\rfloor\),
\(T=\log\lfloor y_t+\eps t\rfloor\). Take \(Z=t^2\). The two integer cutoffs lie in
\([Z^{1/4},Z]\). With one common \(A\) as in
Lemma~\ref{lem:compatible}, put \(v=\log Y\) and center the prime
count as \(P_u(Y)v^2/Y-(v+1)\beta\). Up to a uniform \(o(1)\),
it bounds the similarly centered number of old indices through
\(Y\) from above, by the upper-bound argument of that lemma.
On this range the centered prime count is approximated by the affine function
\[
 R(v)=(v+1)(b_A(u)-\beta)+g_A(u).
\]
Here \(R\) is nonincreasing, \(R(S)\ge\gamma-\beta^2 c-o(1)\)
by inversion, and \(R(S/2)\le\gamma+o(1)\) by the maximum argument. The latter bound uses only \(b_A\le b_\infty\)
and \(g_A\le g_\infty\) followed by maximization at \(v=S/2\).
It needs no estimate for primes at \(Y=e^{S/2}\), which can fall
below \(Z^{1/4}\). Since \(T\le4S\) eventually,
\(R(T)\ge8R(S)-7R(S/2)\ge\gamma-8\beta^2 c-o(1)\). Thus there are at least
\(t+(\beta\eps/4)t/\log t\) eligible primes at the upper cutoff.
For \(K=\lfloor t/\log^2t\rfloor+2\), the number lost to the
cutoff \(K\) and divisors of old indices is at most
\(K+t+\sum_{j\in I}j/K^2=t+o(t/\log t)\). Indeed an integer
having \(m\ge1\) distinct prime factors above \(K\) is at least
\(K^m\ge(m-1)K^2\). The remaining prime gives the extension.
Among sets with ordinary indices at most \(N=t^3\), the total
weight above the sum threshold is at most
\[
  D(N^t+N^{t-1})\,2^{-F_t-ct^2/8+O(t\log^2 t)}=o(\Delta_t).
\]
For larger indices it suffices to discard their union of events,
of relative density at most \(D/2^{N+1}\).

\subsection*{Contributions and use of generative AI}
Ivan Reznikov selected the research problem and directed the AI-assisted research process. The Lean formalization and its verification were delegated entirely to AI agents. The author did not personally review the Lean source code.

OpenAI Codex with GPT-6 and additional model sessions developed
mathematical arguments, performed computations, searched the
literature, selected and interpreted references, and reviewed the
arguments and code. AI systems drafted and edited the abstract,
all sections, tables and bibliography. Some of this work was autonomous.

The agents wrote Lean proofs for this project and adapted parts
of the public Lean developments \cite{arith4,morris,countlean,tan}.
The original formalizations are the work of the cited authors.
The agents ran Lean to check the formal proofs and
\texttt{leanchecker} to replay the local modules.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}